\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,margin=1.04in]{geometry}
\usepackage[hidelinks,
pdftitle={Linear tower height in the induced removal lemma},
pdfauthor={Xiaolin Wang}]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\eps}{\varepsilon}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\newcommand{\twr}{\operatorname{twr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\bad}{\mathcal B}
\newcommand{\exc}{\mathcal Z}
\newcommand{\ix}{\boldsymbol{k}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\para}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}

\title{Linear tower height in the induced removal lemma}
\author{
Xiaolin Wang\thanks{School of Mathematics and Statistics, Fuzhou University, Fuzhou, China. Email: xiaolinw92@163.com.}
}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For a graph $H$ on $h$ vertices, let $\delta_H(\eps)$ be the
largest $\delta$ such that every $n$-vertex graph requiring
at least $\eps n^2$ edge additions or deletions to become
induced $H$-free contains at least $\delta n^h$ induced
copies of $H$.
Conlon and Fox asked whether
$\log^*(1/\delta_H(\eps))=O_H(\log(1/\eps))$
for every fixed graph $H$.
We answer this question in the negative by showing that,
for every fixed $\Delta$, every sufficiently large connected
triangle-free graph $H$ of maximum degree at most $\Delta$
satisfies
\[
    \log^*(1/\delta_H(\eps))=\Theta_H(1/\eps).
\]
For the upper bound on the tower height, we refine a partition
of the vertices in such a way that only $O(1/\eps)$ rounds
of refinement are needed.
For the lower bound, we assign long binary strings to vertices
and recursively compare shorter strings to construct graphs
in which induced copies of $H$ are rare but hard to eliminate.
\end{abstract}

\vspace{8pt}
\section{Introduction}

In 1973, Brown, Erd\H{o}s and S\'os~\cite{BES} asked whether
every $3$-uniform hypergraph on $n$ vertices in which no six
vertices span three edges has $o(n^2)$ edges.
In their celebrated resolution of this problem, Ruzsa and
Szemer\'edi~\cite{RS} developed an argument that yields
what is now known as the \emph{triangle removal lemma},
which states that every $n$-vertex graph containing $o(n^3)$
triangles can be made triangle-free by deleting $o(n^2)$
edges.

The \emph{graph removal lemma} extends this result to arbitrary
graphs. Following earlier work of Erd\H{o}s, Frankl and
R\"odl~\cite{EFR}, it was first stated explicitly by Alon,
Duke, Lefmann, R\"odl and Yuster~\cite{ADLRY} and by
F\"uredi~\cite{Furedi} (see~\cite[Section~1]{survey}).
It states that for every graph $H$ on $h$ vertices and every
$\eps>0$, there exists $\delta>0$ such that every $n$-vertex
graph containing fewer than $\delta n^h$ copies of $H$ can
be made $H$-free by deleting fewer than $\eps n^2$ edges.

A central problem in the study of graph removal lemmas is
to determine the quantitative dependence of $\delta$ on
$\eps$. The standard proof via Szemer\'edi's regularity
lemma~\cite{Sz} gives an upper bound on $1/\delta$ of tower type
with height polynomial in $1/\eps$.
Fox~\cite[Theorem~1]{Fox} gave a new proof of the
graph removal lemma, avoiding the regularity lemma and
reducing the tower height to $O_H(\log(1/\eps))$.

In this paper, we consider the induced version of the graph
removal lemma. In this setting, deleting an edge may create
new induced copies of $H$, and one allows both edge additions
and deletions. Alon, Fischer, Krivelevich and Szegedy~\cite{AFKS}
proved the \emph{induced graph removal lemma}, which states
that for every graph $H$ on $h$ vertices and every $\eps>0$,
there exists $\delta>0$ such that every $n$-vertex graph
containing fewer than $\delta n^h$ induced copies of $H$
can be made induced $H$-free by adding or deleting fewer
than $\eps n^2$ edges.

To state the quantitative results precisely, let $N_H(G)$
denote the number of $h$-vertex subsets of $V(G)$ inducing
a copy of $H$, and let $D_H(G)$ denote the minimum number
of edge additions and deletions required to make $G$
induced $H$-free. Define
\[
    \delta_H(\eps)=\inf\left\{
    \frac{N_H(G)}{n^h}:
    |V(G)|=n\ge 1,\ D_H(G)\ge\eps n^2
    \right\}.
\]
Let $\twr(k)$ denote the tower of twos of height $k$, defined
recursively by $\twr(1)=2$ and $\twr(k+1)=2^{\twr(k)}$.
Write $\log^* x$ for the least number of iterations of the
binary logarithm needed to obtain a value at most one.

The original proof of the induced removal lemma~\cite{AFKS}
relies on a strong version of the regularity lemma and
gives a bound of wowzer type on $1/\delta_H(\eps)$.
Conlon and Fox~\cite[Theorem~1.3]{CF} obtained the first
tower-type bound, showing that
\[
    \log^*(1/\delta_H(\eps))\le (1/\eps)^{O_H(1)}.
\]
Sapir and Shapira~\cite[Corollaries~2 and~3]{SS} subsequently
improved this bound to $O_H(1/\eps^2)$ in general and to
$O_H(\log(1/\eps))$ for host graphs of edge density
$O(\eps)$.

Conlon and Fox (see~\cite[Introduction]{SS}
and~\cite[Problem~3.5]{ICM}) asked whether Fox's bound for
the ordinary graph removal lemma extends to the induced
setting, that is, whether
\[
    \log^*(1/\delta_H(\eps))=O_H(\log(1/\eps))
\]
for every fixed graph $H$.

We answer this question in the negative and determine the
optimal order of the tower height for a large class of graphs.
\begin{theorem}\label{thm}
For every integer $\Delta\ge 2$, there exists $n_0=n_0(\Delta)$
such that every connected triangle-free graph $H$ on at least
$n_0$ vertices with maximum degree at most $\Delta$ satisfies
\[
    \log^*(1/\delta_H(\eps))=\Theta_H(1/\eps)
\]
as $\eps\to 0$.
\end{theorem}

In particular, the optimal tower height is linear in $1/\eps$
even when $H$ is a sufficiently long path or cycle.

\para{Proof overview}
For the upper bound on the tower height, we use a variant
of the regularity argument of Conlon and Fox~\cite{CF}.
The key observation is that, with a suitable choice of
index function, the expected cost of cleaning a partition
can be controlled by the decrease of the index.
This allows us to terminate the refinement process after
$O(1/\eps)$ steps.

The lower bound is the main part of the proof.
We construct graphs that are $\Omega_H(1/t)$-far from being
induced $H$-free but have induced $H$-density at most
$1/\twr(\Omega(t))$. The construction is based on a system
of implications that recursively tests equality of binary
strings whose length grows as a tower in $t$.
The main difficulty is to implement these tests using a
bounded number of vertex classes while ensuring that the
system remains robust under edge modifications.

We prove the upper bound in Section~\ref{upper}.
In Section~\ref{geometry}, we reduce the lower bound to the
construction of such a system of implications, which we
provide in Sections~\ref{tables}--\ref{slices}.

\section{The upper bound on the tower height}\label{upper}

In this section, we prove that for every fixed triangle-free
graph $H$ without isolated vertices,
\[
    \log^*(1/\delta_H(\eps))=O_H(1/\eps).
\]
Let $h=|V(H)|$ and set
\[
    a=\binom h2,\qquad
    c=\frac1{4h^2},\qquad
    \tau=\frac{\eps}{100},\qquad
    \sigma=\frac{c^h\tau^a}{100h^2},\qquad
    k_0=\ceil{100/\eps}.
\]
Let $G$ be an $n$-vertex graph with $D_H(G)\ge\eps n^2$.
We assume that $\eps$ is sufficiently small and that $n$ is
sufficiently large in terms of $\eps$ and $H$, specifying
the latter condition at the end of the proof.

\para{Refining the partition}
Let $\mathcal P=(V_1,\ldots,V_k)$ be a partition of $V(G)$.
For each $i\in[k]$, write $w_i=|V_i|/n$, and let $p_{ij}$
be the probability that two vertices chosen independently
and uniformly from $V_i$ and $V_j$, respectively, are adjacent.
Define
\[
    f(x)=\sqrt{x}+\sqrt{1-x}
    \qquad\text{and}\qquad
    I(\mathcal P)=\sum_{i,j\in[k]}w_iw_j f(p_{ij}).
\]
Note that $1\le I(\mathcal P)\le\sqrt{2}$ and that
$I(\mathcal P)$ does not increase under refinement, by
the concavity of $f$.

Starting with an equitable partition into $k_0$ classes,
we repeatedly apply the following refinement procedure.
Throughout the process, we have $w_i\le\eps/50$ for every
$i\in[k]$.

Apply the cylinder regularity lemma of Duke, Lefmann and
R\"odl~\cite{DLR}, in the form given in~\cite[Lemma~5.1]{CF}, to the
$k$-partite graph formed by the cross edges of $\mathcal P$,
with parameter $\sigma$. Writing
\[
    b_k=\sigma^{k^2\sigma^{-5}},
\]
we obtain a partition of $V_1\times\cdots\times V_k$ into
at most $b_k^{-1}$ cylinders $W_1\times\cdots\times W_k$,
where $|W_i|\ge b_k|V_i|$ for every $i\in[k]$, such that
a uniformly random point lies with probability at least
$1-\sigma$ in a cylinder in which every pair $(W_i,W_j)$,
$i\ne j$, is $\sigma$-regular.

Let $\mathcal Q$ be the common refinement of $\mathcal P$
induced by all the sets $W_i$ arising from these cylinders.
Then
\[
    |\mathcal Q|\le k2^{1/b_k}.
\]
If $I(\mathcal P)-I(\mathcal Q)>\eps/1000$, replace
$\mathcal P$ by $\mathcal Q$ and repeat. Since
$1\le I(\mathcal P)\le\sqrt{2}$, after at most
$\ceil{1000/\eps}$ refinements we obtain a partition
$\mathcal P$ satisfying
\begin{equation}\label{eq:index}
    I(\mathcal P)-I(\mathcal Q)\le\frac{\eps}{1000}.
\end{equation}

\para{Cleaning the cross pairs}
Choose a uniformly random point of
$V_1\times\cdots\times V_k$ and let
$W_1\times\cdots\times W_k$ be the cylinder containing it.
For distinct $i,j\in[k]$, write $q_{ij}=d(W_i,W_j)$.
Conditional on the cylinder, the coordinates of the
random point are independent and uniform in their
respective sets. In particular, $\E q_{ij}=p_{ij}$.
By concavity and Jensen's inequality,
\begin{equation}\label{eq:decrement}
    \sum_{i\ne j}w_iw_j
    \bigl(f(p_{ij})-\E f(q_{ij})\bigr)
    \le I(\mathcal P)-I(\mathcal Q).
\end{equation}
Indeed, conditional on the cylinder, the expected density
between the two classes of $\mathcal Q$ containing the
$i$th and $j$th coordinates is $q_{ij}$, while the diagonal
terms contribute nonnegatively to the index decrease.

For each $i<j$, delete all edges between $V_i$ and $V_j$
if $q_{ij}<\tau$, and add all missing edges between them
if $q_{ij}>1-\tau$. To estimate the expected number of
modifications, write $p=p_{ij}$ and $q=q_{ij}$. Observe that
\[
    p\1_{q<\tau}+(1-p)\1_{q>1-\tau}
    \le 2\tau+2(\sqrt p-\sqrt q)^2
    +2(\sqrt{1-p}-\sqrt{1-q})^2.
\]
Since $\E q=p$, we have
\[
    \E(\sqrt p-\sqrt q)^2
    =2\sqrt p(\sqrt p-\E\sqrt q)
    \le 2(\sqrt p-\E\sqrt q).
\]
Applying the same inequality to $1-p$ and $1-q$ gives
\[
    \E\bigl[p\1_{q<\tau}+(1-p)\1_{q>1-\tau}\bigr]
    \le 2\tau+4\bigl(f(p)-\E f(q)\bigr).
\]
It follows from~\eqref{eq:index} and~\eqref{eq:decrement}
that the expected number of modifications is at most
\[
    \bigl(2\tau+4(I(\mathcal P)-I(\mathcal Q))\bigr)n^2
    \le 0.024\eps n^2.
\]
By Markov's inequality, there exists a cylinder in which
every cross pair is $\sigma$-regular and for which the
number of modifications is less than $\eps n^2/4$.
Fix such a cylinder and perform the corresponding
modifications.

\para{Cleaning within the classes}
Isolate all vertices in classes of size less than
$\eps n/(100k)$, at a cost of at most $\eps n^2/100$
modifications. Since $H$ has no isolated vertices, none
of these vertices can belong to an induced copy of $H$.
For every remaining class $V_i$, we have
\[
    |W_i|\ge un,\qquad
    \text{where}\qquad u=\frac{b_k\eps}{100k}.
\]
Assume that $un\ge 4h^2$.

Make each remaining class $V_i$ a clique if two independent
uniformly random vertices of $W_i$ are adjacent in $G$
with probability at least $c$, and an independent set
otherwise. This requires at most
\[
    \sum_{i=1}^k\binom{|V_i|}{2}
    \le\frac{n^2}{2}\sum_{i=1}^k w_i^2
    \le\frac{\eps n^2}{100}
\]
modifications. Denote the resulting graph by $G'$.
Since fewer than $\eps n^2$ modifications have been made,
$G'$ contains an induced copy of $H$.

\para{Counting induced copies}
Fix an induced copy of $H$ in $G'$ and let
$\phi:V(H)\to[k]$ record the class containing each vertex
of this copy. For each $v\in V(H)$, choose a vertex
$x_v$ independently and uniformly from $W_{\phi(v)}$.
We estimate the probability that the map $v\mapsto x_v$
gives an induced embedding of $H$ into $G$.

First consider the vertices assigned to a single class
$V_i$. If $V_i$ is a clique in $G'$, then at most two
vertices of $H$ are assigned to it, since $H$ is
triangle-free. By construction, their images are distinct
and induce the required subgraph with probability at least
$c$. If $V_i$ is an independent set in $G'$, then the
probability of a collision or an edge among the chosen
vertices is at most
\[
    \binom h2\left(\frac1{|W_i|}+c\right)<\frac14.
\]
Thus, in either case, the probability of obtaining distinct
vertices with the prescribed adjacencies within the class
is at least $c$.

For vertices assigned to different classes, every prescribed
edge or nonedge has density at least $\tau$ between the
corresponding sets $W_i$ and $W_j$ in $G$.
We replace the indicators of these cross relations by
their respective densities, one at a time, keeping the
indicators of all within-class conditions unchanged.
At each step, after fixing all variables except the two
under consideration, the remaining factors have the form
$A(x)B(y)$ for some $[0,1]$-valued functions $A$ and $B$.
By $\sigma$-regularity, integrating over the level sets
of $A$ and $B$ shows that each replacement incurs an
error of at most $\sigma$.

After all replacements, the within-class events are
independent. Hence the probability of obtaining an
induced embedding is at least
\[
    c^h\tau^a-a\sigma\ge\frac{c^h\tau^a}{2}.
\]
Consequently,
\begin{equation}\label{eq:copy-count}
    N_H(G)\ge\frac{c^h\tau^a}{2h!}(un)^h.
\end{equation}

\para{Bounding the tower height}
Define $E_0(x)=x$ and $E_{j+1}(x)=2^{E_j(x)}$.
Since $k\ge k_0$, we have $\sigma^{-1}\le k^{O_h(1)}$
and hence
\[
    b_k^{-1}=2^{k^{O_h(1)}}\le E_2(k)/2.
\]
It follows that each refinement increases the number
of classes from $k$ to at most
\[
    k2^{1/b_k}\le E_3(k).
\]
Set
\[
    m_*=\ceil{1000/\eps},\qquad
    K=E_{3m_*}(k_0),\qquad
    U=\frac{\eps}{100K E_2(K)},\qquad
    n_*=\ceil{4h^2/U}.
\]
Since there are at most $m_*$ refinements, we have
$k\le K$ and $u\ge U$. Thus, for $n\ge n_*$, all the
size conditions above are satisfied, and
\eqref{eq:copy-count} gives
\[
    \frac{N_H(G)}{n^h}\ge\frac{c^h\tau^a U^h}{2h!}.
\]
For $n<n_*$, the existence of a single induced copy of
$H$ gives $N_H(G)/n^h\ge n_*^{-h}$. Therefore,
\[
    \delta_H(\eps)\ge
    \min\left\{n_*^{-h},\frac{c^h\tau^a U^h}{2h!}\right\},
\]
which yields
\[
    \log^*(1/\delta_H(\eps))
    \le 3m_*+\log^* k_0+O_h(1)
    =O_H(1/\eps).
\]
This completes the proof of the upper bound.

\section{Realizing implications inside the forbidden graph}\label{geometry}

Consider pairwise disjoint cliques called groups. A rule uses distinct groups, with one vertex chosen from each. A positive rule designates a conclusion pair and requires it to be a nonedge whenever every other pair is a nonedge. Thus a violation has exactly one edge, at the conclusion. A binary positive rule simply requires a nonedge. One reverse rule on two groups requires an edge. All rules are universal over the indicated choices. An edit set is a set of unordered pairs to flip. The edit degree of a vertex counts incident flips.

\begin{lemma}[Rule system]\label{rules}
There is an absolute integer $A$ with the following property. Fix $0<\gamma<1$. For some $\delta>0$ and each sufficiently large integer $t$, one can take at most $A$ groups of equal size $m$ and at most $A$ rules as above, with a graph on the groups satisfying the following.
\begin{enumerate}
\item Two distinguished groups carry uniform $L_t$-bit labels, where $2^{L_t}\ge\twr(\floor{t/2}+2)$. Every original violation contains a pair of equally labelled vertices, one from each distinguished group.
\item In any extension of this graph as an induced subgraph, after at most $\delta m^2/t$ edits, some rule has a violating tuple all of whose vertices have edit degree at most $\gamma m$ in the whole graph.
\end{enumerate}
The size $m$ may be any multiple of a suitable integer depending on $t$.
\end{lemma}

We now deduce the lower bound on the tower height in Theorem~\ref{thm} from Lemma~\ref{rules}. Increase $A$ to at least three. Choose $n_0(\Delta)$ large enough that $h>2A+2\Delta$ and $H$ contains a geodesic of length $10(A+2)$. This is possible by bounding a ball of radius $r$ by $\sum_{j=0}^r\Delta^j$.

\para{Marking vertices}
On the geodesic take $A+1$ edges starting at distances $4,14,\ldots,10A+4$ from its first vertex. For each edge take the maximum full degree in the union of the radius-two balls around its endpoints. Choose $uv$ minimizing these maxima and write $D$ for the minimum. From each other ball union select one vertex attaining the corresponding maximum. These auxiliary choices have degree at least $D\ge2$ and are at pairwise distances at least five and at distance at least seven from $\{u,v\}$, by geodesicity.

For a positive rule of width $a$ mark $u,v$ for its conclusion and any $a-2$ of the auxiliary choices for the other groups. For the reverse rule mark just two auxiliary choices. At each marked position put the corresponding group of the rule. At each unmarked position put a fresh private $m$-clique used only by this rule. Pairs of positions with at least one private clique are complete or empty according to $H$. Join every private vertex to all vertices outside its rule. The graph between the original groups stays as given. Write $G$ for the result.

\para{Locating a copy}
Any induced $H$ in $G$ contains at most $2A$ original group vertices by triangle-freeness. Of its more than $2\Delta$ private vertices, all belong to one rule. Indeed, each represented rule has all but at most $\Delta$ of them, by the degree of any of its private vertices. No point outside that rule can belong to the copy. Each private clique supplies at most one vertex, since two would be adjacent with identical outside neighbours, impossible in a connected triangle-free graph of order at least three.

\para{Counting empty positions}
Call a mark double if it supplies two vertices, the maximum possible. Every private neighbour position of a double is empty. These sets of forced empty positions are disjoint, by the separation of the marks and the absence of common neighbours of $u,v$. Each mark has at least two private neighbour positions, except that $u,v$ have at least one. The number of empty positions equals the number of doubles, since there are $h$ vertices and $h$ positions. Thus all marks are occupied, only $u,v$ can double, and each doubled endpoint has degree two in $H$. Its sole private neighbour, the next vertex of the geodesic on its outer side, is missing. There are no other empty positions. For the reverse rule, edge count now forces a nonedge between the marks.

For a positive rule, every vertex of $H$ of degree greater than $D$ lies outside the radius-two neighbourhood of $uv$. Its position is occupied once and its degree cannot decrease. Indeed, every lost private neighbour or changed incidence at $u,v$ affects only that neighbourhood, and each other mark keeps all its private neighbours. Since the copy has the same value of
\[
 \sum_x \max\{d(x)-D,0\}
\]
as $H$, no auxiliary mark, even one of degree exactly $D$, can have an edge to another mark.

Suppose $b\in\{1,2\}$ endpoints double. Compared with $H$, remove $uv$ and the two geodesic edges at each missing neighbour, at least $1+2b$ distinct edges in all. The two endpoint groups contribute $b$ internal edges and at most $b$ edges between them, since those edges form a matching by triangle-freeness. No further edges can be gained, a contradiction. With no doubles, equality of edge counts forces the edge $uv$. We have proved that every copy contains an original violation.

\para{Counting and distance}
Write $n=|G|\le A(h+1)m$. The equal-label pairs cover every copy, so
\[
 N_H(G)\le 2^{-L_t}m^2 n^{h-2}.
\]
Choose $\gamma<1/(10h^2)$. After at most $\delta m^2/t$ edits take the tuple in Lemma~\ref{rules} and sample one point independently from each private clique of its rule. A pair involving a private choice was changed with probability at most $\max(\gamma,\delta/t)$, using the edit degree bound for a fixed tuple vertex. The union bound gives a surviving copy. Thus $D_H(G)/n^2>\delta/(A^2(h+1)^2t)$. Taking $t=\floor{\delta/(2A^2(h+1)^2\eps)}$ gives $\log^*(1/\delta_H(\eps))=\Omega_H(1/\eps)$, as required.

The examples can also be obtained at every sufficiently large prescribed order for each fixed $t$. Take the largest fitting multiple and pad by isolated vertices. This changes the normalized distance by at most a factor four and can only decrease the normalized count.

\section{Tables for testing equality}\label{tables}

We now prove Lemma~\ref{rules}. Throughout, a true relation means a nonedge. We first describe rules on abstract groups, called roles. Each role is a finite uniform probability space with specified coordinates. Extra independent coordinates and equal multiplicities are allowed. In a rule every pair other than the conclusion is a premise. An unused pair is set constantly true and protected by a binary positive rule. Such a protection has no premises. One rule at a time may be tested on any tuple of the indicated roles.

A level-$i$ \emph{request} compares two roles called its endpoints, each carrying a uniform $L_i$-bit string, its payload. Its original relation is equality of payloads. Only the top request has this relation replaced by constant false. The aim is to force nonedges on matching payloads even after editing. Each request has a table of rules, some of whose pairs are themselves requests one level lower. We will use the following three steps.
\begin{enumerate}
\item A projection tree reduces equality to bit tests. Parity checks prevent small edits from spoiling different bit tests at every vertex.
\item The induction in Section~\ref{induction} bounds the exceptional indices separately for each common payload. It applies to families of requests sharing roles.
\item Sections~\ref{physical} and~\ref{slices} realize all tables with a bounded number of groups and verify the hypotheses of the induction. A short label selects which relation a pair reads.
\end{enumerate}

\subsection{Projections and addresses}

Fix a sufficiently large absolute integer $L_0$. At level zero use one extra role with a uniform $L_0$-bit string. A ternary rule concludes the endpoint relation from equality of each endpoint string to this third string. These two premises are direct comparisons.

At level $i\ge1$ put
\[
 B=L_{i-1},\qquad d=\floor{B^{1/100}},\qquad
 q=2^{2^s}\ \text{least of this form with }q\ge4d,\qquad
 L_i=2^d\log_2q .
\]
All vector spaces over fields of characteristic two use fixed binary bases. Regard a payload as a vector of length $2^d$ over $\F_q$. Split into equal halves $a,b$ and project to $a+jb$ for each $j\in\F_q$. Repeat for $d$ steps. Split the resulting field element into two elements of $\F_{\sqrt q}$ by a binary linear isomorphism, and project once over that field. Continue halving the bit length and projecting, ending with a bit over $\F_2$. Any two distinct children determine their parent. Write $\pi_p$ for the composition at node $p$, including the identity at the root. The number $M$ of leaves and the successive branching factors $q_r$ satisfy
\[
 M=q^d\prod_{j=0}^{s-1}2^{2^j}=q^{d+1}/2,\qquad
 \prod_r(1-1/q_r)=(1-1/q)^d\prod_{j=0}^{s-1}(1-2^{-2^j})>1/8.
\]
Indeed the first factor is at least $3/4$, and after the factor $1/2$ the product is at least $1-1/4-1/16-1/256-\cdots$.

Encode nodes by depth and the list of directions with fixed zero padding. Use
\[
 Q=Q_i=2^{(d+s)\log_2 q+\ceil{\log_2(d+s+1)}}
\]
possible addresses, viewed as $\F_Q$, with invalid addresses allowed. There are fewer than $2M\le Q$ nodes. Each role has independent uniform indices $k_j$ of $L_{j-1}$ bits, $1\le j\le i$, jointly independent of its payload at this level. Its local data, specified below for new roles, are independent of these indices.

There are eight main roles, the two endpoints in singleton classes and six new roles in three classes of size two. Each new main role has a uniform payload as its entire local data. A pair from different classes is active. In $k_i$ reserve eight independent vectors of $\F_Q^{40}$ indexed by the main role names, padding with unused bits. This fits since $\log Q=O(d\log d)=o(B)$. The endpoint pair has the root address. For any other active pair the address is the dot product of the two vectors indexed by the opposite role. Its relation tests validity of the address $p$ and equality of the two projections at $p$. The top endpoint exception remains in force.

For each active pair $U,V$ fix a two-element class $W,W'$ disjoint from their classes. Add a rule with conclusion $UV$ and the four comparisons of $U,V$ to $W,W'$ as premises, with $WW'$ constantly true. Impose the following extra condition, implemented in Section~\ref{circuits}. The address of $UV$ is an internal node $p$, the addresses of $UW,VW$ coincide at one child of $p$, and those of $UW',VW'$ coincide at a different child. Thus originally the premises imply equality of the parent projections. Both old endpoints can occur together here only as the conclusion pair.

\subsection{Protecting the leaves}

Use $N=2M$ bit positions in eight parts of size $n_1=N/8$. Take three independent layers of checks. In each layer check $\ell\in[n_1]$ meets one position in each part, given by an independent uniform permutation of $[n_1]$ in that part. We may fix the permutations so that every set of $1\le w\le\alpha N$ positions has more than $w/2$ checks meeting it exactly once, for an absolute $\alpha>0$.

Indeed for $j=\floor{7w/4}$ the probability that some such set meets at most $j$ checks is bounded for this $w$ by
\[
 \binom Nw\binom{3n_1}j (j/n_1)^{3w}
 \le [C(w/N)^{1/4}]^w .
\]
For a fixed choice of checks this uses sampling without replacement in each part and layer. The exponent follows from $3-1-j/w\ge1/4$. Choose $\alpha$ small so the bracket is at most $1/2$. Splitting the sum at $\sqrt N$ gives $o(1)$. More than $7w/4$ incident checks and $3w$ incidences imply the claim.

Require even parity on every check. The binary solution space has dimension at least $N-3n_1\ge M$. Choose $M$ independent coordinate functionals and renumber within parts to put the chosen coordinates first. Put the leaf bits in lexicographic order on these coordinates in part order. A fixed linear right inverse extends them to a word $C(z)$ for every payload $z$. Finding the coordinate for a leaf needs just eight interval endpoints.

Each part has one position role. Its local data are a uniform position in that part, a fair claimed bit and a uniform tail of $B-1-\log_2 n_1$ bits, independent and together of length $B$. A main role with payload $z$ accepts the position point if its bit agrees with $C(z)$. This is their original pair relation. For each active pair and each part add a rule concluding the active relation from both acceptances, conditional on the address being a leaf and the position being its chosen coordinate.

Each layer has one check role. Its local data are a uniform check in the layer, a uniform even assignment to its eight positions and eight independent uniform tails of the above length. For each part a level-$(i-1)$ request compares the position role's entire data with the corresponding position, bit and tail read from the check role. Both strings are uniform by the permutation property and parity. For each main role, layer and part, conclude acceptance in that part from the other seven acceptances and all eight comparisons. The rule contains one main point, one check point and eight position points. Parity proves its original validity.

\subsection{Implementing the conditions}\label{circuits}

The internal and leaf conditions above read only $O(d\log d)$ bits of each input. A main input is its entire $k_i$, and a position input is its entire local string. The tests have Boolean circuits of size $O((d\log d)^5)=o(B)$. Indeed binary coordinates for field multiplication are bilinear forms, dot products have 40 terms, and we can enumerate depths to test prefixes, padding and child directions. Removing the padding from a leaf gives its binary rank, since the branching factors are powers of two. Interval comparisons and subtraction locate its position. The large map $C$ is used only in the pair relations.

We describe explicitly a three-point interpolation construction in the spirit of Ben-Or, Goldwasser and Wigderson~\cite{BGW}. We need uniformity of individual comparison strings as well as of individual roles. Give each main and position role a single sender shared by all its tests. A lower request compares the input with the sender's uniform $B$-bit input. In each conditional rule include the relevant senders and three new calculation roles private to this test. All message checks below are lower requests, one per communicating pair.

Represent the circuit using addition, multiplication and constants over $\F_4$, with the three calculation roles at the distinct nonzero points $\alpha_1,\alpha_2,\alpha_3$. Use independent fair field elements for all fresh slopes.
\begin{enumerate}
\item For each used input bit $b$, its sender sends $b+\alpha_j r$ to role $j$ with one fresh slope $r$ for this bit and test. The three values represent a linear polynomial with constant term $b$.
\item Addition and constants are local. For a product of two wires with values $a_j,b_j$ at $j$, let $\lambda_j$ be the interpolation weights at zero for degree at most two. Role $j$ sends
$\lambda_j a_j b_j+\alpha_k r_j$ to role $k$, using a fresh slope $r_j$ for this gate and computing its own term locally. Each recipient sums the three terms, giving evaluations of a linear polynomial with the correct constant term.
\item After the last gate, role $j$ uses a fresh slope $r_j$ to send $\alpha_k r_j$ to each $k$, computing its own term locally. Each $k$ adds the three terms to its output. For the resulting output values $w_j$ each calculation pair compares its full list of messages in both directions in a common order, appending $(w_j-1)/\alpha_j$ on side $j$. Each sender and recipient compare their list of input messages.
\end{enumerate}
The local data of a sender consist of its input and all its independent slopes across tests. Each calculation role has its own slopes and a free coordinate for each incoming message from others, all independent uniform. Outgoing messages are computed from these data in circuit order. Complete each short comparison to $B$ bits by a separate independent tail at each end, included in its local data. This fits since the records have length linear in the number of gates and used input bits.

If all comparisons hold, circuit order forces an actual evaluation. The final appended values agree precisely when the output is one. Conversely, on any fixed full inputs giving one, run the calculation with independent slopes and use matching uniform tails independently for each pair. Unused data are sampled freely. Each sender is uniform conditional on its input. Each calculation role is uniform unconditionally, since in each round incoming messages contain the other parties' fresh independent slopes with nonzero coefficients, independently of the recipient's own fresh slope, even given the past.

Finally each individual comparison string is uniform on either role's free data. For a calculation pair, each outgoing symbol uses a fresh own slope and the incoming symbol is a fresh free coordinate. The appended symbol still contains the final incoming symbol from the third role with nonzero coefficient, unused in this pair's message list. The sender comparisons are uniform by the same fresh slopes or free coordinates. Joint uniformity of different comparisons on one role is unnecessary.

\para{Consistency and size}
The same main--sender comparison is used throughout a table. A position role has its sender comparison and three check comparisons. Calculation roles have private names for each test. All co-occurring pairs have a consistent prescription, including the evaluation pairs and the constant pairs. Include binary protections only for pairs prescribed constantly true, never for the top endpoint pair. There are 25 active pairs, 25 internal tests, 200 leaf tests and $8\cdot3\cdot8$ parity rules. There are
\[
 8+8+3+16+3(25+200)=710
\]
roles including endpoints, and $16+24+25\cdot15+200\cdot12=2815$ distinct lower comparisons. In particular $C_*=10^4$ bounds both the number of roles and the total number of comparison ends. Each main role is an endpoint of just one direct lower comparison. This last fact will prevent multiplication of losses in the induction.

\section{Stability of the tables}\label{induction}

Consider any finite families of requests through level $t$. Each request has a fixed table as above. Each lower comparison is a member of the preceding family with exactly the same endpoint spaces, lower index maps $k_1,\ldots,k_{i-1}$, payload functions, designated good sets and edited relation, up to exchanging ends. All these choices precede the selection of points. Each role has a designated set of good points. The local blocks described above have their stated laws independently of the indices, with the remaining coordinates sampled as extra copies. Write $\widehat R$ for an edited pair relation. We assume the following.
\begin{enumerate}
\item Every positive rule holds on all tuples of good points, including binary protections.
\item The fraction of points that are not good in any role is at most $p_0$. For a new role $Y$ of a positive level $i$ with local data $a_Y$, there is a set $S_Y$ of local data such that
\[
 \Pr(Y\text{ point is not good}\mid a_Y=a)\le\kappa\quad(a\notin S_Y).
\]
In each level-$i$ table the sum of the probabilities of these sets over its new roles is at most $A_i$, where $\sum_{i=1}^t A_i\le\omega$. This is a bound per table at each level.
\item From each fixed good point the proportion of changed pairs into any other role of its table is at most $\lambda$, measured on that entire role.
\end{enumerate}
The two endpoints of a request need no conditional goodness estimate given their payloads. We use $p_0+2\lambda<2^{-L_0}$.

\begin{lemma}\label{stable}
For sufficiently large fixed $L_0$ and sufficiently small positive $\kappa,\lambda,\omega$, each level-$i$ request has an exceptional set $\exc$ of payloads of proportion at most $\eta_i$. For each $z\notin\exc$ each endpoint has an exceptional set $\bad(z)$ of its own index tuples $\ix_{\le i}=(k_1,\ldots,k_i)$ of proportion at most $\beta_i$. Any two good points at the endpoints with this common payload and indices outside their respective sets satisfy $\widehat R$. One may take $\eta_0=\beta_0=0$ and, with $\theta=10^{-4}$,
\begin{align}
 \eta_i&=A_i,\qquad T_i=\theta^{-1}(A_i+C_*\eta_{i-1}),\notag\\
 \beta_i&=\beta_{i-1}+\eta_{i-1}+T_i+C_*Q_i^{-36}.\label{rec}
\end{align}
The bounds can be made uniformly smaller than $1/100$.
\end{lemma}

\begin{proof}
At level zero, for a fixed matching good pair the witnesses with the same string occupy proportion $2^{-L_0}$. Losses from bad points and two changed rows total at most $p_0+2\lambda$. This proves the base case.

Fix a positive-level table. Write $\beta=\beta_{i-1}$, $\eta=\eta_{i-1}$ and
\[
 Z=\kappa+A_i+C_*(\eta+\beta),\qquad P=Z+T_i.
\]
We use $Z$ sufficiently small relative to $\alpha$ throughout and justify the choices at the end. For exceptional strings define the corresponding index exclusion to be empty. A point passes its lower comparisons if it is good and avoids, at every comparison end on this role, the exceptional string and the exceptional lower indices for its actual string. When both points pass and the records match, induction gives the edited nonedge.

\para{Fixed inputs}
For any new nonmain role $Y$, each lower record is a function of its local data. Mark the local data in $S_Y$ or giving any exceptional lower string. The sum of the marked proportions over these roles is at most $A_i+C_*\eta$. Off the marks, conditional on the full local data, failure to pass has probability at most $\kappa+C_*\beta$, by independence of the lower indices. In particular the unconditional failure rate on each such role is at most $Z$.

For each sender forbid the inputs on which the conditional marked proportion exceeds $\theta$. The sum of forbidden input proportions is at most $T_i$. At each remaining fixed input the sender fails with probability at most $\theta+\kappa+C_*\beta$. This thresholding charges only marked local data.

Call a main point usable if good and outside the following index exclusions. Its sole lower comparison has record $k_i$. Exclude $k_i$ in the corresponding exceptional string set, $\ix_{<i}$ in the lower exclusion for $k_i$, and $k_i$ forbidden by its sender. This costs at most $\eta+\beta+T_i$ in index measure, independently of the main payload. A position point is usable if it passes and its input is not forbidden by its sender. The unusable proportion on each position role is at most $P$.

For fixed usable points satisfying an internal or leaf condition, sample the accepting calculation of Section~\ref{circuits}. The probability that any sender or calculation role fails to pass is at most $7(\theta+Z)<1$. Thus the conditional rules can be applied directly to these fixed points whenever their other premises hold. All extra pairs prescribed constantly true are protected on good tuples.

\para{One exceptional leaf set for all main points}
Fix any good main point $x$ with payload $z$. Call a position missing for $x$ if among points at that position claiming the correct bit of $C(z)$, more than $0.01$ are rejected in the edited relation. Its missing set $S(x)$ has density at most $200\lambda$ in each part, by the row bound and the fair bit.

For one check and one prescribed even assignment, sample a uniform check point with these data. In each part independently sample a position point matching the corresponding record. Before any exclusions, the eight position points are independent uniform in their respective position and bit classes, because the eight tails are independent. Call the check bad if for some even assignment the probability that any of the nine points fails to pass exceeds $0.001$. Averaging over checks and uniform even assignments gives uniform marginals in the respective roles. The set $D_0$ of bad checks therefore satisfies
\[
 |D_0|/N\le (3/8)\,128\cdot1000\cdot9 Z .
\]
It is independent of the choice of $x$.

Every check meeting $S(x)$ once belongs to $D_0$. Use the actual assignment from $C(z)$. Rejection only at the missing position has probability greater than $0.01(0.99)^7>0.009$. Outside $D_0$ we could have this event while all nine points pass, contradicting the parity rule. The same unique-intersection assertion holds for a union of missing sets, by considering a set containing the unique position. Take $200\lambda<\alpha/2$. If the union first exceeded $\alpha N/2$ while adding the sets one at a time, it would still have size at most $\alpha N$, forcing $|D_0|>\alpha N/4$. Thus the entire union has size at most $2|D_0|$ by expansion.

Also discard positions where for some bit the unusable fraction exceeds $1/10$. There are at most $20NP$ such positions. Pull both discards back to the chosen leaf coordinates. The resulting set $F$ satisfies
\[
 |F|/M\le 4|D_0|/N+40P<1/8.
\]
For usable main points whose actual pair address is a leaf outside $F$ and whose projections there agree, the correct bit admits a usable position point accepted by both, by a union bound of $1/10+2\cdot0.01$. The leaf rule forces their nonedge.

\para{Finding a common witness at a prescribed address}
Exclude as payloads the union of $S_W$ over the six new main roles $W$, of measure at most $A_i$. Fix any remaining $z$. In each such role let $H_W$ be the set of current indices $k_i$ supporting at least one usable point of payload $z$. By the conditional goodness bound and independence of indices, its density is at least
$1-\kappa-\eta-\beta-T_i\ge0.95$.

Fix a node $p$, a parent pair $U,V$, and one of its two designated witness roles $W$. Put $Q=Q_i$. For parent indices $x,y$ with nonzero components towards $W$, the condition that both addresses to $W$ equal $p$ defines a set $A(x,y)$ of witness indices of density $Q^{-2}$. The two dot products use separate components on $W$. Call the pair failing if the relative density of $H_W$ there is below $0.7$.

Take a maximal family of failing pairs in which the components on the $U$ side are pairwise nonproportional and likewise on the $V$ side. If its size is $r>0$, the functions $Q^2\1_{A(x,y)}$ of a uniform witness index are pairwise independent with mean one and variance at most $Q^2$. Indeed each side gives a rank-two linear map for two selected pairs, and the sides are independent. Their average has inner product below $0.7$ with $\1_{H_W}$, whereas the constant one gives at least $0.95$. Cauchy--Schwarz gives $0.25\le Q/\sqrt r$, so $r\le16Q^2$.

Exclude at each parent the zero component and all multiples of the components on its side of this family. Maximality covers all failures. In dimension 40 the loss per side is at most $Q^{-40}+16Q^{-37}$. Taking the union over at most $Q$ nodes and at most $8\cdot7\cdot6$ ordered triples gives for each main role an exclusion $J_U(z)$ of measure at most $C_*Q^{-36}$. For two surviving parent indices the desired witness can also avoid its own exclusion, which costs at most $C_*Q^{-34}$ inside the double fibre. All exclusions were computed with the original sets $H_W$ fixed.

\para{Propagation}
Restrict all main roles to usable points with full payload $z$ and current index outside their $J(z)$. Call a node occupied if some active pair of such points has that address and is an edge after editing. An occupied internal node has at most one unoccupied child. Otherwise fix a pair witnessing occupancy and use its two designated witness roles for two different unoccupied children. The previous paragraph supplies the points. All four parent--witness pairs are nonedges by nonoccupancy, and the witness pair is protected. The internal rule gives a contradiction.

If the root is occupied, more than $M/8$ leaves are occupied by the branching product, contrary to the bound on $F$. Thus the root is unoccupied. Adding $J(z)$ to the index exclusions of the two original endpoints proves \eqref{rec}. The dependence on $z$ is allowed because the bound holds separately for every nonexceptional $z$.

\para{Parameters}
The recursion gives
\[
 \max_i\beta_i\le [1+\theta^{-1}(1+C_*)]\omega+C_*\sum_{i\ge1}Q_i^{-36}.
\]
For large $L_0$ we have $L_i\ge2L_{i-1}$ and $Q_i\ge L_{i-1}$, so the sum can be arbitrarily small. Choose $L_0$ large and $\kappa,\omega$ small enough that $Z<10^{-12}\alpha$ at every step. Since $T_i\le\theta^{-1}Z$, all the inequalities used above follow. Finally take $\lambda$ small enough for the missing-set bound and take $p_0+2\lambda<2^{-L_0}$. No factor greater than one multiplies the previous index exclusion in \eqref{rec}.
\end{proof}

\section{A bounded number of groups}\label{physical}

We turn the tables into actual rules on a bounded number of cliques. A pair of vertices needs an unambiguous relation even when it serves many tables. Moreover all the pairs in a rule must refer to the same table. We encode the relation by a field element and test the list of elements by auxiliary groups.

\subsection{Records and relation codes}

Take $P_0=712$ principal groups of size $m$, indexed by colours. Reserve the last two colours for the top endpoints. In every principal group put the following mutually independent data, with exactly uniform frequencies.
\begin{itemize}
\item The indices $k_1,\ldots,k_t$ and a uniform $L_t$-bit string.
\item For each $1\le i\le t$, one local block $a_{i,Y}$ for each new role name $Y$ of the level-$i$ table, with the law of its local data. The name specifies the position in the table, including the test number for calculation roles. It is independent of the endpoint colours and the functions used for their payloads.
\item Short vectors specified below, and an independent copy number to realize the multiplicities.
\end{itemize}
The top strings in the two reserved colours are the distinguished labels.

At level $i<t$ a fixed finite list of names specifies the allowed payload functions. One name means $k_{i+1}$. For the others list each end of each lower comparison in a level-$(i+1)$ table. At a main end we already use $k_{i+1}$. Every other end reads just one local block $a_{i+1,Y}$ and returns its $L_i$-bit record. All functions are uniform and independent of $\ix_{\le i}$. The list has bounded size since neither the wiring between roles nor the names of comparisons depend on how the old payloads were obtained. The circuits within roles may vary with the level.

Allow every pair of distinct colours except the reserved pair as endpoints at every $i<t$, with any two payload names in increasing colour order. Denote the corresponding equality by $E_i(f,g)$. At $i=t$ use only the reserved pair with its two top strings, with relation constantly false. Assign all new roles distinct ordinary colours avoiding both endpoints, in a fixed order. This is possible since there are at most 708 new roles. At level zero give the extra role an unused ordinary colour and use $k_1$ as its string. Every lower comparison in a positive-level table is exactly an allowed $E_{i-1}$, with at least one ordinary colour.

Set $\ell=\ceil{\log_2(t+1)}$ and $R=2^{h_0+\ell}=\Theta(t)$ for a sufficiently large fixed $h_0$. Use binary coordinates in $\F_R$. We specify a nonzero code for each co-occurring pair except the reserved pair. On each colour pair a code specifies a single function of the two points.
\begin{itemize}
\item An endpoint equality $E_i(f,g)$ has a header specifying its names in colour order, followed by the $\ell$ bits of $i$. A lower comparison uses this very code, with its own level and names.
\item Any other pair has a header recording the table type (base, intermediate or top), the endpoint colours and names and the pair of role positions. Append the level. Reuse this code in every occurrence of that pair in the table, including binary protections.
\end{itemize}
There are only constantly many headers, which we take distinct and nonzero. The specifications distinguish the two directions even for asymmetric functions. Unassigned codes give false. The reserved pair always gives false in the original graph.

Take $D=4P_0$ and $l=2D+1$. At each point of colour $c$ put an independent uniform vector $v_{c,d}\in\F_R^l$ for each other colour $d$. A pair of colours $c,d$ reads the code
\[
 s=v_{c,d}\cdot v_{d,c},
\]
using the vectors at the two points. This specifies all relations between principal groups.

\subsection{Checking the entire list of codes}\label{guards}

For each rule of a table, including each binary protection, require the prescribed codes on \emph{all} its pairs, including the conclusion, skipping only the reserved pair. Group the requirements by table type, endpoint colours and names, and rule position. For an intermediate table this leaves $1\le i<t$ free. Its list has fixed headers with low parts $i$ or $i-1$. The base and top lists are fixed. There are a bounded number of these templates. We require a match to one complete list in a template.

Here and below all bounds on the number of groups or rules are absolute and independent of $t$. Put $b=\floor{(\log_2 t)/50}$. The matching test is a bounded-size circuit with gates taking at most two $b$-bit blocks and returning one such block by an arbitrary function. Split all vectors into blocks, padding short blocks with zeros. There are boundedly many blocks. Each output block of a dot product is the exclusive-or of boundedly many functions of two input blocks by binary bilinearity. One can compare blocks and subtract one with a borrow using boundedly many gates. For the intermediate case read $i$ from one required low part, adding one if it encodes $i-1$, check the range and compare every entry, retaining a carry bit to avoid overflow. If no entry varies, just check the fixed list.

For each template introduce private auxiliary cliques of size $m$. Use one for each input block and one for each gate. An input label is a block and is compared to the corresponding principal point. A gate label consists of its inputs and correct output, at most $3b$ bits. Check every wire by equality between its two labels. Require the final output to be true by comparison to a further group carrying the constant one. Make each pair involving an auxiliary group a nonedge precisely when all checks on that pair pass, including vacuous checks. These instructions apply within this template. No auxiliary group belongs to another template. Use each allowed label equally often. Repeated uses of an input or gate output share one label. A matching tuple of principal points thus has an accepting extension, and any accepting extension certifies the entire list.

Use one actual positive rule on these principal and auxiliary groups, retaining the principal conclusion pair. Use one actual reverse rule directly on the reserved groups. Put edges on remaining unspecified pairs and inside every group. There are boundedly many groups and rules. All label spaces are finite, so a common multiple $m$ realizes all required distributions. In particular the auxiliary groups do not enter the dimension $l$.

\para{Original violations}
An original positive violation certifies an entire list. With these codes the principal relations are exactly the table relations on the indicated local data. The lower comparisons in its premises, if present, are true equalities. Thus the interpolation checks, parity rules, leaf rules, binary protections and level-zero rule have their stated original validity. Only an internal rule concluding the top pair can fail. It then gives two equal child projections in distinct directions, forcing equal top strings. The reverse rule holds originally. Since $L_{i+1}\ge 2^{\floor{L_i^{1/100}}}$, for sufficiently large fixed $L_0$ we have $L_{i+2}\ge 2^{L_i}$ and hence $2^{L_t}\ge\twr(\floor{t/2}+2)$.

\para{Edited tuples}
Fix at most $\delta m^2/t$ flips, including any external ones. Call a point healthy if its total edit degree is at most $\gamma m$. Suppose every actual rule holds on all healthy tuples. In colour $c$ set aside a set $B_c$ consisting of points with a zero vector in some direction or with total edit degree greater than $\lambda m/(2R)$. Then
\begin{equation}\label{cost}
 \sum_c |B_c|/m\le 4(R/t)\delta/\lambda+o(1).
\end{equation}
For large $t$ all remaining points are healthy.

Fix any tuple of remaining principal points matching a template, and fix an accepting assignment of labels. Choose each auxiliary point independently within its prescribed label. Each fibre has size at least $m2^{-3b}$. The probabilities of a nonhealthy auxiliary point, a changed principal--auxiliary pair, and a changed auxiliary--auxiliary pair are bounded respectively by
\[
 \frac{2\delta\,2^{3b}}{\gamma t},\qquad
 \frac{\lambda\,2^{3b}}{2R},\qquad
 \frac{\delta\,2^{6b}}{t}.
\]
All are $o(1)$, with boundedly many events. Thus every matched logical rule holds on the edited principal tuple, including matched binary protections. This holds pointwise, as the accepting extension can be chosen separately for each tuple. The matching test always uses the original labels.

\section{Simultaneous realization after editing}\label{slices}

It remains to find spaces for the roles on which all needed codes are fixed and the row and local data hypotheses of Lemma~\ref{stable} hold. The edit set and $B_c$ are fixed before the choices in this section.

\subsection{Slices and row estimates}

For each $c<d$ choose an independent uniform $G_{cd}\in\GL_l(\F_R)$. A seed for colour $c$ is a list $z=(z_d)_{d\ne c}\in(\F_R^*)^{P_0-1}$. For a seed $z$ at $c$ and $w$ at $d$, $c<d$, restrict the corresponding vectors to
\[
 v_{c,d}=G_{cd}(z_d,x,0)^{\mathsf T},\qquad
 v_{d,c}=G_{cd}^{-\mathsf T}(w_c,0,y)^{\mathsf T},
 \qquad x,y\in\F_R^D .
\]
A slice $U(c,z)$ uses the product of these restrictions over directions, with uniform free coordinates and all other data unchanged. The code between any two such slices is constantly $z_dw_c$.

We give two second moment estimates. In both, the implied constants may depend on $P_0$. For any fixed $[0,1]$-valued function of the vectors in one colour, write $M_G$ for its mean on one fixed seed's slice and $M$ for its unrestricted mean. Then
\begin{equation}\label{moment}
 \E_G |M_G-M|^2=O(R^{-D}).
\end{equation}
Indeed a fixed free parameter maps to a uniform nonzero vector in each direction. Two independent choices of the parameter agree in one specified direction with probability $R^{-D}$. Otherwise the two vectors before applying the common transformation are linearly independent, by their common nonzero first coordinate. Their images are uniform over ordered pairs of linearly independent vectors. Conditioning two uniform vectors on linear independence costs $O(R^{1-l})$ in total variation. Across all directions the first and second moments therefore differ from $M$ and $M^2$ by $O(R^{-D}+R^{1-l})$. The estimate holds with other data fixed or averaged out.

For a source point $u$ in colour $c$ with nonzero vector towards $d$, let $e_{d,s}(u)$ be its edited fraction into the full group of colour $d$ conditional on code $s\ne0$ (also using the dot product for the reserved pair). The conditioning event has measure $1/R$. Thus $e_{d,s}(u)\le\lambda/2$ off $B_c$. For fixed seeds as above let $\widehat e(u)$ be the edited fraction into the target slice. Then for $s=z_dw_c$,
\begin{equation}\label{row}
 \E_G\E_{u\in U(c,z)}|\widehat e(u)-e_{d,s}(u)|^2=O(R^{-D}).
\end{equation}

To see this, fix the source free parameters and its remaining data and condition only on the image of this single source point. In the shared direction the image of a fixed target parameter is uniform on the affine hyperplane of dot product $s$ with that source vector. Two distinct target parameters give a uniform ordered pair of distinct points there. Indeed, in coordinates where the source is $e_1$, its stabilizer contains the matrices
\[
 \begin{pmatrix}1&r\\0&A\end{pmatrix},
 \qquad A\in\GL_{l-1}(\F_R).
\]
On dual vectors $(s,v)$ their inverse transposes act by $v\mapsto A^{-\mathsf T}(v-sr^{\mathsf T})$. This gives all invertible affine maps since $s\ne0$, hence transitivity on ordered distinct pairs. Conditional uniformity on the corresponding coset proves the assertions. The other orientation follows by replacing a matrix by its inverse transpose. The cost of conditioning two hyperplane points to be distinct is $R^{1-l}$. All other target directions still use independent matrices. The same one- and two-sample calculation as in \eqref{moment}, now for the row's edit indicator, proves \eqref{row} after averaging over the source parameters.

For each source slice let $F_{c,z}$ be the points for which the deviation in \eqref{row} exceeds $\lambda/2$ for some target slice of another colour. There are at most $P_0^2R^{2(P_0-1)}$ ordered slice pairs. By \eqref{row},
\[
 \E_G\sum_{c,z}\Pr_{U(c,z)}(F_{c,z})
 =O_{\lambda,P_0}(R^{2(P_0-1)-D})=o(1).
\]

\subsection{Paying for each local block once}

Write $a$ for all data except the short vectors, including the copy number. Let $h_c(a)$ be the conditional fraction in $B_c$ given $a$ in the full group, and $h^G_{c,z}(a)$ the analogous fraction on a slice. By \eqref{moment} at fixed $a$,
\[
 \E_G\E_a\max_z|h^G_{c,z}(a)-h_c(a)|
 \le\left(\sum_z\E_G\E_a|h^G_{c,z}(a)-h_c(a)|^2\right)^{1/2}
 =O(R^{(P_0-1-D)/2})=o(1).
\]
Fix matrices for which the sum of the row exceptional fractions and these averaged maxima summed over colours is $o(1)$, possible by averaging. In a slice declare points outside $B_c\cup F_{c,z}$ good. They satisfy the row bound $\lambda$. Set
\[
 g_c(a)=\max_z \Pr_{U(c,z)}(B_c\cup F_{c,z}\mid a),\qquad
 \bar g_c=\E_a g_c(a).
\]
The law of $a$ is unchanged on each slice. Thus $\bar g_c\le |B_c|/m+o(1)$, bounding the maximum contribution of the row exceptions by their sum.

For each new-role block $a_j=a_{i,Y}$ put $g_{c,j}=\E[g_c\mid a_j]$. The centred functions $g_{c,j}-\bar g_c$ are orthogonal by independence of the blocks. Their inner products with $g_c-\bar g_c$ are their squared norms. Consequently
\[
 \sum_j\Var(g_{c,j})\le\Var(g_c)\le\bar g_c .
\]
Here the indices shared between roles are not counted as local blocks. For $\bar g_c<\kappa/2$ set $S_{c,j}=\{a_j:g_{c,j}>\kappa\}$. Outside this set the conditional failure probability on \emph{every} slice is at most $\kappa$, and
\[
 \sum_{c,j}\Pr(S_{c,j})\le 4\kappa^{-2}\sum_c\bar g_c .
\]
Fix the parameters of Lemma~\ref{stable}, with $p_0<1/100$. Since $R/t$ is bounded, \eqref{cost} allows $\delta>0$ so small that for all large $t$ each $\bar g_c<\min(\kappa/2,p_0)$ and the last sum is at most $\omega$. Set $A_i$ equal to the contribution of level $i$ to this sum. A table uses each such block at most once. The estimates are uniform over all tables and seeds.

\subsection{Closing the induction}

At each $i<t$ take every allowed endpoint equality $E_i(f,g)$ and every pair of endpoint seeds whose product in the common direction is its code. At the top take all pairs of reserved seeds. For each request complete the seeds of its entire table to realize every prescribed code. Indeed the roles have distinct colours. Each pair thus uses a separate coordinate at each end. If one factor is fixed divide its nonzero code by that factor, and if neither is fixed take one factor equal to one. The only pair with both factors fixed is already correct or reserved.

Every tuple from a rule in these slices matches its template. Section~\ref{guards} gives all the positive rules on good tuples. When a lower comparison is used, its two slices, payload functions, good sets and edited relation are exactly those of a request included at the lower level. The choices for the other roles of that lower table are immaterial to the comparison. Thus Lemma~\ref{stable} applies to these families.

Fix any two top seeds. Choose a common uniform payload and, given it, uniform points of the two slices with that payload. The marginals are uniform. The probability of a nongood point or any exception is at most $2p_0+\eta_t+2\beta_t<1$, since the indices are independent of the payload. We obtain a good pair forced to be a nonedge. Both vertices are healthy, so the actual reverse rule forces an edge. This contradiction proves Lemma~\ref{rules} and completes the proof of Theorem~\ref{thm}.\hfill$\square$
\section{Concluding remarks}

This paper was generated by GPT-6.3 Astra. The author has
checked the proof overview of Theorem~\ref{thm} and finds
the overall argument convincing.

GPT-6.3 Astra also provided a longer proof of the following
generalization of Theorem~\ref{thm}. For every fixed integer
$q\ge 0$, every sufficiently large connected graph $H$ in
which each edge lies in at most $q$ triangles satisfies
\[
    \log^*(1/\delta_H(\eps))=\Theta_H(1/\eps)
\]
as $\eps\to 0$.

Since the author has not yet reviewed the outline of this
longer proof, it is omitted from the current version on
Hexagon. The author plans to include it in a future update.

\pdfbookmark[1]{\refname}{references}

\end{document}